\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\hypersetup{hidelinks,pdfauthor={Sunay Venkat}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\w}{\mathrm w}
\title{Integer-power separation does not force rational-dilation separation}
\author{Sunay Venkat}
\date{14 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct an algebraically independent set with divergent reciprocal-logarithmic
weight, arbitrary prescribed proximity to selected integers and growing integer-power
separation on tails. Nevertheless, every tail contains arbitrarily close rational-dilation
pairs for each member of a dense family. The necessary integer-power finite-state
lemmas and their proofs are included. This supplies a contrasting construction to the
bounded-denominator rational-power example in the companion paper.
\end{abstract}
\paragraph{Attribution and status.}
Apicella's rational counterexample and private-prime construction are prior
work. The contribution developed here is the additional theorem stated
below, not a new resolution of the original convergence question.
This consolidated research draft preserves the supplied mathematical
arguments; no independent expert acceptance or historical priority is claimed.
\section{Main theorem and its meaning}
Put $\w(x)=1/(x\log x)$ and
$\Lambda=\{2^u/3^v:u,v\in\N\}$.

\begin{theorem}\label{contrast}
For every $\varepsilon:\N\to(0,\infty)$ there is a countably infinite
$A=\{a_1,a_2,\ldots\}\subset(2,\infty)$, algebraically independent over $\Q$, with
$\sum_{a\in A}\w(a)=\infty$, global $|ka-b|>1$ for ordered distinct
$a,b\in A$ and all $k\in\N$, and distinct integer anchors satisfying
$|a_i-z_i|<\varepsilon(z_i)$.
For every $d\in\N$ and $H>0$, some finite removal gives
\[
 |ka^r-b^s|>H
 \qquad(a\ne b,\ k\in\N,\ 1\le r,s\le d).
\]
Nevertheless, for every $\lambda\in\Lambda$, every $\eta>0$ and
every finite $F\subset A$, there are distinct $a,b\in A\setminus F$
with $|\lambda a-b|<\eta$.
\end{theorem}

\paragraph{A dense family of obstructions.}
The set $\Lambda$ is dense in $(0,\infty)$. Indeed $\log2/\log3$ is irrational
by unique prime factorization. Density of an irrational rotation modulo one,
including every tail of its orbit, gives for every real $x$ and $\epsilon>0$
arbitrarily large $u\in\N$ and an integer $v$ with
$|u\log2-v\log3-x|<\epsilon$. Taking $u$ sufficiently large ensures $v>0$.
Exponentiating gives the claim. In contrast, the companion paper's rational-power
theorem gives growing tail gaps at every fixed positive rational dilation
\cite{companion}. The two examples therefore separate integer-power control
from rational-dilation control.
\section{Finite-state tools for integer powers}
All inputs used for the mass-generating steps are proved in this section.
They use only integer-power geometry, not the stronger bounded-denominator
geometry of the companion paper. Every private prime may be taken greater
than $200$: all new private primes below exceed a grid containing a prime
factor greater than $200$, and preparation keeps the private primes fixed.
\subsection{Squarefree level selection.}
Let $\Omega(n)$ count prime factors with multiplicity.

\begin{lemma}\label{select}
If $E\subset\N$ is periodic with density $\delta>3/4$, then beyond
every threshold $N\ge2$ there is a finite nonempty $P\subset E\cap[N,\infty)$
with $W(P)>1/1000$ such that all its elements are squarefree and
have the same value of $\Omega$.
\end{lemma}
\begin{proof}
Write $L=\log\log X$ and $S(X)=\sum_{2\le n\le X}\w(n)=L+O(1)$.
For $\sigma=1+1/\log X$, the Euler product and integral test give
\[
 \sum_{p\le X}\frac1p
 \le e\sum_{p\le X}p^{-\sigma}
 \le e\log\zeta(\sigma)
 \le e\log(1+\log X)\le3L+O(1).
\]
Also $\sum_p\sum_{j\ge2}p^{-j}\le
\sum_{m\ge2}1/(m(m-1))=1$. Consequently
$T(X)=\sum_{p^j\le X}p^{-j}\le3L+O(1)$, and
\[
 \sum_{2\le n\le X}\Omega(n)\w(n)
 =\sum_{p^j\le X}p^{-j}
       \sum_{m\le X/p^j}\frac1{m\log(p^jm)}
 \le S(X)(T(X)+1)\le3L^2+O(L).
\]
For this bound the terms $m\ge2$ are dominated by $S(X)T(X)$;
the $m=1$ terms are at most $S(X)$ since prime powers are distinct.

The constant $C_2=\sum_p p^{-2}$ is less than $1/2$. An elementary
bound, counting all odd integers at least seven instead of primes, is
\[
 C_2\le\frac14+\frac19+\frac1{25}
             +\frac1{49}+\frac1{14}<\frac12.
\]
Indeed $\sum_{j\ge0}(7+2j)^{-2}\le1/49+\int_0^\infty(7+2t)^{-2}\,dt$.
The union bound over $p^2\mid n$ gives
\[
 \sum_{\substack{2\le n\le X\\ n\ \mathrm{not\ squarefree}}}\w(n)
 \le C_2 S(X)+O(1).
\]
Here $m\ge2$ in $n=p^2m$ contributes at most $p^{-2}S(X)$,
and the $m=1$ contributions have convergent total.
Periodicity gives $\sum_{n\in E\cap[N,X]}\w(n)=\delta L+O_{E,N}(1)$.
Thus the squarefree terms in this set have weight
at least $(\delta-C_2)L+O_{E,N}(1)$, with $\delta-C_2>1/4$.
Those with $\Omega(n)>\lfloor60L\rfloor$ have weight at most
$L/20+O(1)$ by the first-moment bound.
The remaining at most $60L$ positive levels have total weight
greater than $L/5+O_{E,N}(1)$. If every level had weight at most
$1/1000$, their total would be at most $3L/50$, a contradiction
for large $X$. A level of sufficient weight supplies $P$.
\end{proof}

\begin{lemma}\label{integergeometry}
Let $P$ be squarefree, contained in one level of $\Omega$, and
coprime to an integer $D$. If $n,n'\in P$ are distinct, then
\[
 |k(Dn)^r-(Dn')^s|\ge D
 \qquad(k,r,s\in\N).
\]
\end{lemma}
\begin{proof}
Equality of the two powered expressions would imply that every prime
dividing $n$ divides $Dn'$, hence divides $n'$. Squarefreeness and
equality of the numbers of prime factors imply $n=n'$, a contradiction.
Their nonzero difference is an integer divisible by $D$.
\end{proof}

Ordinary primitivity is insufficient for this lemma:
$\{12,18\}$ is primitive, but $27\cdot12=18^2$.
The squarefree equal-level condition supplies the stronger
prime-support antichain used here.

\subsection{States and dense preparation.}
A finite state has labeled rational points $x_i>2$, positive integer
tags $\tau_i$, positive integer degree caps $c_i$, distinct odd private
primes $p_1,\ldots,p_t$, an assignment $h(i)$, and representations
\[
 x_i=p_{h(i)}u_i/v_i,\qquad u_i,v_i\in\N.
\]
It is admissible if
\begin{gather}
 |kx_i^r-x_j^s|>\min(\tau_i,\tau_j)
 \quad\left(i\ne j,\ k\in\N,\ 1\le r,s\le\min(c_i,c_j)\right),
                                                        \tag{G}\label{G}\\
 x_i>4\tau_i p_{h(i)},                                  \tag{S}\label{S}\\
 p_j\nmid u_i\quad\hbox{for all }i,j,\qquad
 p_{h(i)}\nmid v_i,\qquad
 \sum_j1/p_j<1/100.                                     \tag{P}\label{P}
\end{gather}
It is prepared if, in addition, every $u_i$ is a prime larger
than every private prime and $\sum_i1/u_i<1/200$.
The empty state is prepared. Empty maxima of point sets are zero.

\begin{lemma}\label{prepare}
Fix the tags, caps, private primes and assignments, with the prime sum
less than $1/100$. The set of prepared rational states is dense in
every nonempty open geometric region satisfying \eqref{G}--\eqref{S}.
It can avoid the zero sets of any finite collection of nonzero
real polynomials.
\end{lemma}
\begin{proof}
Let $M=\prod_jp_j$, and prescribe any sufficiently large lower bound
$B$ for the prime quotients $u_i$. For an assigned prime $p$, numbers
$pu/v$ with $u>B$ prime and $v\equiv1\pmod M$ are dense in
$(0,\infty)$. To approximate $z>0$, let $u\to\infty$ through primes
and choose a positive $v\equiv1\pmod M$ nearest $pu/z$.
Then $|pu/v-z|\le zM/(2v)\to0$.
Take $B>\max(200m,\max_jp_j)$, where $m$ is the number of coordinates.
The resulting representations satisfy \eqref{P} and the preparation
bound. The coordinatewise product of these dense scalar sets is dense.
The complement of finitely many nonzero polynomial zero sets is open
and dense, which proves the final assertion.
\end{proof}

\begin{lemma}\label{open}
For fixed finite tags, caps and assignments, the geometric region
\eqref{G}--\eqref{S} is open.
\end{lemma}
\begin{proof}
Restrict coordinates locally to $[a,b]$ with $1<a<b$.
Put $C=\max_i c_i$ and $T=\max_i\tau_i$.
For $k>(b^C+T)/a$ all relevant inequalities are automatic,
since $x_i^r\ge a$ and $x_j^s\le b^C$.
Only finitely many strict continuous inequalities remain.
\end{proof}

\subsection{A residue estimate for two powers.}
\begin{lemma}\label{residue}
Let $D\ge2$, $R,C\ge1$ be integers and $p,q$ be distinct primes
larger than both $D$ and $C$. Put $b=Dpq/(pq-1)$.
There is a periodic set $\mathcal B_{p,q}\subset\N$ of density at most
$3RC^4/D$ with the following property: if $\ell$ is coprime to $pq$
and outside $\mathcal B_{p,q}$, then
\[
 |b^r h-(D\ell)^s|>R
 \qquad(h\in\Z,\ 1\le r,s\le C).
\]
\end{lemma}
\begin{proof}
Fix $r,s$ and put $m=\min(r,s)$, $Q=(pq)^r$.
Failure of the inequality gives an integer
\[
 z=D^{r-m}(pq)^r h-D^{s-m}(pq-1)^r\ell^s,\qquad
 |z|\le \frac{R(pq-1)^r}{D^m}.
\]
Modulo $Q$ the coefficient of $\ell^s$ is a unit.
For each $z$, the resulting congruence has at most $s^2$ unit solutions
modulo $Q$. Indeed modulo $p$ a degree-$s$ polynomial has at most $s$
roots; each unit root lifts uniquely from $p^j$ to $p^{j+1}$ because
$p>s$ and the derivative $s\ell^{s-1}$ is a unit. The same argument
applies to $q$, and the Chinese remainder theorem gives $s^2$.
This defines a periodic exceptional set, restricted to units, of density
at most
\[
 s^2\left(\frac{2R}{D^m}+\frac1{(pq)^r}\right)
 \le \frac{3Rs^2}{D}.
\]
Take the union over $1\le r,s\le C$ and use
$C\sum_{s=1}^C s^2\le C^4$.
\end{proof}

\subsection{The finite extension.}
\begin{lemma}\label{extend}
Fix $\varepsilon:\N\to(0,\infty)$ and a prepared finite state.
Let integers $R,C\ge1$ be at least, respectively, every old tag
and every old cap. There is a finite admissible extension, preserving
all old values and arithmetic data, whose new points all have tag $R$
and cap $C$, and whose total new weight exceeds
\[
 \frac{\gamma}{RC^4},\qquad \gamma=\frac1{128000}.
\]
Each new point $y$ has an integer anchor $z\ge2$ with
$0<y-z<\min(\varepsilon(z),1/4)/4$.
The resulting state need not be prepared.
\end{lemma}
\begin{proof}
Choose an odd prime $l>200$ different from all private primes and
all numerator primes of the prepared state. For a sufficiently large
$K\in\N$ set
\[
 D=l^K\prod_i u_i^{c_i}\ge64RC^4.
\]
Every private prime avoids $D$, and
$\sum_{\pi\mid D,\ \pi\ {\rm prime}}1/\pi<1/100$.
For an initial point $x_i=p u_i/v_i$, an exponent $1\le r\le c_i$,
and a label $\ell$ not divisible by $p$, write $w=D/u_i^r\in\N$.
For every $s\ge1$,
\[
 |kx_i^r-(D\ell)^s|
 = (x_i/p)^r
       |kp^r-D^{s-1}wv_i^r\ell^s|>4\tau_i\quad(k\in\Z).       \tag{1}
\]
The integer factor is nonzero modulo $p$ and
$(x_i/p)^r>(4\tau_i)^r\ge4\tau_i$.

Keep this $D$ fixed while adding
$J=\lfloor D/(16RC^4)\rfloor$ blocks. Each new block has
\[
 y_n=\frac{Dnpq}{pq-1}\quad(n\in P),                         \tag{2}
\]
and tag $R$, cap $C$, private prime $p$, numerator quotient
$u_n=qDn$, and denominator $v_n=pq-1$.
Maintain auxiliary prime sum $\sum 1/q<1/100$ for the blocks
inserted in this round; no such sum is required for earlier rounds.

After $j<J$ blocks, choose a new prime $p$ larger than $D,C$,
all current private primes, all current numerator quotients, and
$\bigl(1/100-\sum_i1/p_i\bigr)^{-1}$.
The enlarged private-prime sum stays below $1/100$.
Let $E$ be the periodic set of positive labels coprime to $D$,
divisible by no current private prime (including this $p$) and no
auxiliary prime $q$ of this round, and avoiding the $j$ sets
$\mathcal B_{p_i,q_i}$ from Lemma~\ref{residue}.
The density satisfies
\[
 \mathrm d(E)>1-\frac1{100}-\frac1{100}-\frac1{100}
                    -\frac{3jRC^4}{D}
 \ge\frac{97}{100}-\frac3{16}>\frac34.                       \tag{3}
\]
Equation (1) controls every initial point and Lemma~\ref{residue}
controls every point in a block already inserted at this scale:
in the latter case take $h=kn^r$.
Consequently, for every current point $x$ of tag $\tau_x$ and cap $c_x$,
\[
 |kx^r-(D\ell)^s|>\tau_x
 \quad(k\in\Z,\ \ell\in E,\ 1\le r,s\le c_x).               \tag{4}
\]

Use Lemma~\ref{select} to choose $P\subset E$ in one squarefree
$\Omega$-level with $W(P)>1/1000$, beyond a threshold ensuring
\[
 \min P\ge2D,\qquad
 D\min P>\max\left(4Rp,\ \max_{x\ {\rm current}}x^{c_x}+R+2\right).
                                                                    \tag{5}
\]
At the integer vector $(Dn)_{n\in P}$, Lemma~\ref{integergeometry}
gives all required within-block distances at least $D>R$.
By Lemma~\ref{open}, the within-block geometric inequalities remain
valid when (2) is sufficiently close to this vector.

Write each current rational point in lowest terms as $A_x/B_x$.
Choose the auxiliary prime $q$ arbitrarily large, greater than
$D,C,p,\max P$, every current private prime, and
$\bigl(1/100-\sum_{\rm current\ round}1/q_i\bigr)^{-1}$.
Primes are unbounded, so additionally impose, for every $n\in P$,
\begin{gather}
 0<y_n-Dn<\tfrac14\min(\varepsilon(Dn),1/4),                 \tag{6}\\
 |y_n^s-(Dn)^s|<
 \min\left(1,\ \min_{\substack{x\ {\rm current}\\1\le r\le c_x}}
                         B_x^{-r}\right)
 \qquad(1\le s\le C),                                    \tag{7}
\end{gather}
omitting the second minimum for an empty state, and impose all the
within-block inequalities just obtained. These are finitely many
conditions valid for all sufficiently large $q$, since $y_n\to Dn$.

For a current point $x$, integer tags and the lattice
$kx^r-(Dn)^s\in B_x^{-r}\Z$ upgrade (4) to
$|kx^r-(Dn)^s|\ge\tau_x+B_x^{-r}$.
Condition (7) therefore gives $|kx^r-y_n^s|>\tau_x$ for all
$k\in\Z$ and $1\le r,s\le c_x$.
In the reverse direction (5) implies
$ky_n^r-x^s>R+2\ge\tau_x$ for all positive $k$ and all required
$r,s$, since $y_n^r\ge y_n>x^{c_x}+R+2$.
Together with the within-block inequalities these prove \eqref{G}.
Condition (5) also gives $y_n/p>4R$.

All private primes avoid $u_n=qDn$: they avoid $D$, avoid $n\in E$,
and avoid $q$ by its size. The new private prime avoids its own
denominator $pq-1$ and all old numerator quotients by its choice.
Thus \eqref{P} is preserved. The auxiliary prime sum remains below
$1/100$, and all primes $p,q$ in this round exceed $D,C$, as needed
for the residue lemma. This completes one block insertion.

Finally $y_n<2Dn\le n^2$ gives $\w(y_n)>\w(n)/(4D)$.
Each block adds weight $>1/(4000D)$.
Since $J\ge D/(32RC^4)$, the whole round adds weight
$>1/(128000RC^4)$. The anchors $z=Dn$ satisfy (6).
\end{proof}

\section{Insertion of a prescribed ratio pair}
Use the states of the preceding section, with their private-prime assignments.
Lemma~\ref{extend} gives a birth-weight gain greater than
$\gamma/(RC^4)$, where $\gamma=1/128000$. Lemmas~\ref{prepare} and
\ref{open} provide the dense preparation and finite geometric openness used below.
The ratio-pair insertion need only return an admissible state; preparation
is performed afterwards in an open approximation band and is not required
to preserve an exact rational ratio.
\begin{lemma}[Adding a prescribed ratio pair]\label{pair}
Let a prepared state as above be given, let $R,C$ dominate its tags
and caps, and fix $\lambda=2^u/3^v\in\Lambda$.
It has a finite admissible extension by two points $\alpha,\beta$
of tag $R$ and cap $C$, preserving the old points, such that
$\beta=\lambda\alpha$.
The points have integer anchors $z_\alpha,z_\beta$ with
$0<\alpha-z_\alpha<e(z_\alpha)/4$ and
$0<\beta-z_\beta<e(z_\beta)/4$, where
$e(z)=\min(\varepsilon(z),1/4)$.
\end{lemma}
\begin{proof}
Choose, as in Lemma~\ref{extend}, a grid
$D=l^K\prod_i U_i^{c_i}>R$, with $l>200$ prime different from
all numerator and private primes. Thus $D$ is coprime to $6$ and
to every private prime.
For an initial point $x_i=p_iU_i/V_i$, any $r\le c_i$ and $s\ge1$,
and any label $\ell$ not divisible by $p_i$, the grid identity from Lemma~\ref{extend} is
\[
 |kx_i^r-(D\ell)^s|
 =(x_i/p_i)^r
 \left|kp_i^r-D^{s-1}(D/U_i^r)V_i^r\ell^s\right|>4\tau_i.
\]
It holds for all integer $k$ by reduction of the integer factor modulo $p_i$.

Choose a fresh private prime $p>D,C$, larger than every old numerator
quotient and large enough to preserve the private reciprocal sum.
Choose a prime $N$ larger than $D$, $p$ and every old private prime,
and large enough that both $D3^vN$ and $D2^uN$ exceed
$4Rp$ and $\max_i x_i^{c_i}+R+2$.
The two labels $3^vN$ and $2^uN$ avoid all private primes:
the latter exceed $200$, and $N$ is a larger distinct prime.
The grid identity therefore controls both labels against every old
source power, and the ordering controls the reverse direction.

At the integer pair $(D3^vN,D2^uN)$ there is no exact integer
power-multiple relation in either order. A source involving $3^vN$
has prime factor $3$, absent from $D2^uN$; in the reverse order the
distinguishing prime is $2$. Every nonzero powered difference is
an integer multiple of $D$, hence has absolute value at least $D>R$.

Now take an auxiliary prime $q$ arbitrarily large and set
\[
 \alpha=\frac{D3^vNpq}{pq-1},\qquad
 \beta=\frac{D2^uNpq}{pq-1}.
\]
Then $\beta=\lambda\alpha$ exactly.
As $q\to\infty$, both coordinates approach their integer anchors.
Finite geometric openness protects all their within-pair conditions.
For an old point with reduced denominator $B_i$, the grid distance
exceeds the integer tag by at least $B_i^{-r}$.
Choose $q$ large enough that the target powers, for all exponents
at most $C$, move by less than the minimum of these finitely many
lattice margins. This protects all old-source multipliers at once;
the reverse ordering persists. Also impose the stated anchor
bounds and $q$ larger than all private primes.
The new quotients $qD3^vN,qD2^uN$ avoid every private prime, and the
own denominator $pq-1$ avoids $p$. The new private prime avoids old
quotients by its size. All state invariants hold.
\end{proof}

\section{Fusion and proof of Theorem~\ref{contrast}}
Enumerate the members of $\Lambda$ in a sequence $\lambda_j$ in
which each appears infinitely often. At macro-stage $j$ set
$R=C=t_j$, where $t_j^5\le j<(t_j+1)^5$.
Perform two finite steps, with one preparation-and-box operation
after each.

First apply Lemma~\ref{extend}, keeping all old centers.
It adds birth weight $>\gamma/t_j^5\ge\gamma/j$.
Prepare a new center and choose nested closed boxes exactly as in
the nested-box construction below, retaining all birth windows and avoiding the
first $2j-1$ polynomial zero sets whose variables are present.

Second apply Lemma~\ref{pair} with $\lambda=\lambda_j$.
For its new labels require the additional open condition
\[
 |\lambda_j x_{\alpha_j}-x_{\beta_j}|<2^{-j}.
\]
This open region contains the just-extended rational center, because
its ratio is exact. Intersect it with the old interval interiors,
new birth windows, and the strict geometric region.
Dense preparation gives a center there avoiding the first $2j$
currently applicable polynomial zero sets.
Choose nested rational-endpoint closed boxes inside that open region,
with diameters at most $2^{-2j}$. Use diameters at most $2^{-(2j-1)}$
in the first step. Preserve all previous boxes and conditions.

Here is the limit argument explicitly. Enumerate all nonzero integer-coefficient
polynomials in finitely many variables among the coordinate labels. After each
finite extension, intersect the old interval interiors, the new birth windows
and the open geometric region. This intersection contains the extended rational
center. Lemma~\ref{prepare} supplies a prepared center off all currently
required polynomial zero sets. Choose positive-length rational-endpoint closed
boxes inside that open intersection, inside the polynomial complements and,
for a ratio insertion, inside its prescribed approximation band. Each old
coordinate interval is nested and its diameter tends to zero, so it has a
unique limiting coordinate. For any fixed finite constraint, all its final
coordinates lie in a closed box already contained in its strict solution set.
Every polynomial is eventually treated; clearing denominators proves algebraic
independence. Tags and caps $t_j$ tend to infinity, so discarding the finitely
many early labels gives every prescribed integer-power gap and exponent bound.
Each point stays within $e(z)/4$ of its rational birth value and the birth
value within $e(z)/4$ of its anchor. Thus it satisfies the prescribed error.
Equal anchors would contradict the global distance greater than one.
It yields distinct algebraically independent limits, the prescribed
integer closeness, global integer separation and the growing
integer-power tail gaps. Each limit weight is greater than one
quarter of its birth weight, so the mass steps alone give
$\sum_{j\le J}\gamma/(4j)$ and divergence.

The limiting pair born in the second step obeys
$|\lambda_j\alpha_j-\beta_j|<2^{-j}$, since its entire ratio-stage box lies
in that strict open band. These pairs have disjoint labels.
For fixed $\lambda\in\Lambda$, infinitely many indices have
$\lambda_j=\lambda$. A finite $F$ meets only finitely many of these
pairs. Choose a later such index with $2^{-j}<\eta$.
This proves the final assertion of Theorem~\ref{contrast}.

In particular the example fails the bounded-denominator conclusion
already at $d=2$, $H=1$: use $\lambda=2/3$ and swap the arbitrarily
late pairs to obtain distances for $3/2$ tending to zero: the swapped error is $3/2$ times the original error.
The stronger construction and this contrast example therefore give
two different rational-dilation behaviours under the same divergent
weight, algebraic independence, integer closeness and integer-power
tail conditions.
\section*{Attribution, provenance and limits}
Apicella's rational counterexample and private-prime method are prior work.
The companion paper treats the rational-power-separated construction; the
present article proves a different example with contrasting rational-dilation
behaviour. The algebraic and field consequences of algebraic independence
apply here as well. This manuscript was consolidated with ChatGPT/Codex
assistance from the supplied research drafts and their finite-state companion.
No independent expert acceptance, Lean verification or historical-priority
certification is claimed for this version.

\end{document}